\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A local limit theorem for power-free integers in short intervals},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\cB}{\mathcal B}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathbf H}
\newcommand{\zzj}{z_j}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\scr}{\mathcal S}
\newcommand{\F}{\mathcal F}
\newcommand{\Ga}{\varphi}
\newcommand{\LP}{\mathcal L}
\begin{document}
\begin{center}
{\LARGE\bfseries A local limit theorem for power-free\\[3pt]
integers in short intervals\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
How often does an interval of length $H$ contain exactly $j$
squarefree integers? We prove a Gaussian approximation to the
natural frequency, uniform in $j$, with error $o(H^{-1/4})$.
In particular the largest frequency is asymptotic to
$(2\pi C_2)^{-1/2}H^{-1/4}$, where $C_2$ is Hall's variance
constant. This determines the leading term in the concentration
problem studied by Grimmett and by Grimmett and Hall.

The result holds for $r$-free integers and joint counts on
disjoint intervals of length comparable to $H$. It extends to
finite differences of every fixed order and to conditioning on
a feasible pattern with up to $\delta_r(\log H)^r$ presences and
$\delta_r\log H/\log\log H$ absences. With exact counts in the
central range the counting path converges after normalization
to a fractional Brownian bridge. We also treat intervals sampled
up to $X$ when $H\le c_r(\log X)^r$.
For natural frequencies we give a joint version with sums of the
M\"obius function.

The functional limit theorem of Gorodetsky, Mangerel and
Rodgers supplies weak convergence. The main step is to recover
variance of order $H^{1/r}$ from short progressions with large
prime-power steps, conditionally on the smaller primes. At higher
frequencies we use the exact law of the sites left by the
largest prime powers.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{The most frequent count}\label{sec:question}

Fix an integer $r\ge2$. An integer $n\ge1$ is $r$-free if $p^r\nmid n$
for every prime $p$. Let $N_H(a)$ count the $r$-free
integers in $(a,a+H]$, for positive integers $a,H$. The frequency
\[
    p_H(j)=\lim_{X\to\infty}\frac1X
        \#\{1\le a\le X:N_H(a)=j\}
\]
exists for every $H$ and $j$ by the pattern theorem of Mirsky
\cite{Mir}. How large can one of these frequencies be?

Consider first squarefree integers. Hall \cite{Hall} showed that
the variance is asymptotic to $C_2\sqrt H$, with
\[
 C_2=\frac{\zeta(3/2)}{\pi}\prod_p
                   \left(1-\frac3{p^2}+\frac2{p^3}\right).
\]
Hence a positive proportion of the mass lies on $O(H^{1/4})$
integers. The largest frequency must be at least of order
$H^{-1/4}$. In his discussion of a conjecture of Hall,
Grimmett \cite[p.~3, Theorem~2]{G} proved
\begin{equation}\label{eq:grim}
  1\ll H^{1/4}\max_j p_H(j)\ll\sqrt{\log H}.
\end{equation}
Grimmett and Hall \cite[Theorems~1 and 2, pp.~286--287]{GH}
treated more general sieves. For $r$-free integers their
upper bound is $O_r(H^{-1/(2r)}\sqrt{\log H})$. Gorodetsky, Mangerel and Rodgers \cite{GMR}
identified the limiting distribution on the scale $H^{1/4}$.
Even a Gaussian limit on that scale would be compatible with
concentration on one parity. The question here concerns a single
integer.

Write
\[
 \alpha=\frac1r,\qquad \rho=\frac1{\zeta(r)},\qquad
 \sigma=\sigma_H=\sqrt{C_r H^\alpha},\qquad
 \Ga(x)=\frac{e^{-x^2/2}}{\sqrt{2\pi}} .
\]
Here $C_r$ is the variance constant given below in
\eqref{eq:constant}. All limits with respect to $H$ are through
positive integers tending to infinity.

\begin{thm}\label{th:one}
For every fixed $r\ge2$,
\begin{equation}\label{eq:local}
 \sup_{j\in\mathbb Z}
 \left|\sigma p_H(j)-\Ga\left(\frac{j-\rho H}{\sigma}\right)\right|
 \longrightarrow 0 .
\end{equation}
In particular,
\[
 \max_j p_H(j)\sim\frac{H^{-1/(2r)}}{\sqrt{2\pi C_r}}.
\]
For large $H$ the maximizers consist of one integer or two
consecutive integers, each of the form $\rho H+o(\sigma)$.
\end{thm}

The assertion about the number of maximizers uses additional
information. The difference $p_H(j+1)-p_H(j)$ has a Gaussian
derivative as its profile on scale $\sigma^{-2}$. Similarly the
second difference has scale $\sigma^{-3}$. Together these give
strict log-concavity throughout every fixed central range. We
will obtain all fixed differences at once.

\subsect{Where the logarithm enters}
The natural frequencies can be computed by removing one uniform
random residue class modulo each $p^r$, independently over the
primes. A prime power $b=p^r>H$ can remove at most one site.
For $r=2$ the sum of the probabilities of hitting the interval is
\[
        \sum_{p^2>H}\frac H{p^2}\asymp\frac{\sqrt H}{\log H}.
\]
Even treating these hits as independent contributions to the
count would give a standard deviation smaller than $\sigma$ by
a factor of order $\sqrt{\log H}$. This is the size of the
loss in \eqref{eq:grim}.

To obtain the full scale we go below $H$. For example, a square
$p^2$ of size $H^{1-\delta}$ strikes along a progression of
length about $H^\delta$. The number of sites on this progression
still available to be removed now matters. Before exposing the
smaller primes, the progression sees a copy of the smaller-prime
sieve, by coprimality. Its variance has order $\sqrt H/p$.
Summing over
\[
             H^{1-\delta}<p^2\le H^{1-\delta/2}
\]
gives order $\sqrt H$ by Mertens' theorem. For the argument to
work we need these variances \emph{after} exposing the smaller
primes, so that the remaining choices are independent. We show
that a two-point estimate suffices to preserve them. We also
bound the error of subtracting a site twice.

This approximation controls frequencies up to $(\log H)^2$ in
units of the inverse standard deviation. At higher frequencies
even a small error in the count can change the phase by order
one. There we keep the exact count and return to the prime
powers larger than $2H$. The logarithmic loss is harmless in
that range.

\subsect{What else can be fixed}
Keraitis \cite[Sections~3.1 and 3.2]{KA} has used a common
band of primes to bound joint small-ball probabilities for
counts in separated blocks. There the moduli exceed the span of
the blocks. Fourier inversion controls hits counted with
multiplicity, and an allowance for repeated hits fits within a
growing tolerance. That bound is used for an adaptive iteration
with a changing endpoint. Here we keep unit lattice resolution
for each of a fixed number of macroscopic intervals. In
particular we need both a source of variance below the window
length and control of the exact deletions above it.

The estimates allow us to inspect one of two groups of primes
while retaining the other for Fourier inversion. This will let
us prescribe both the status of individual sites and the exact
totals on several intervals. In particular one can ask what the
counting path looks like in a window with exactly the most
frequent count. Its limit is a fractional Brownian bridge pinned
at zero. We also find the probability of seeing the $k$th next
$r$-free integer at a specified distance. That probability retains
a factor depending on the prime powers dividing the distance.

Sections~\ref{sec:statements}--\ref{sec:bridges} state and prove
the joint results. Section~\ref{sec:conseq}
treats congruences and the signs of central minors of the
probability matrix. Sections~\ref{sec:positions}
and~\ref{sec:integers} give the spacing and finite-sample
consequences. Section~\ref{sec:mobius} treats the joint law of
the squarefree count and the sum of the M\"obius function. Only
that section uses a theorem on signs.

\section{Several intervals and prescribed sites}\label{sec:statements}

\subsect{The probability space}
Put $\cB=\{p^r:p\text{ prime}\}$. For $b\in\cB$ let $A_b$
be independent and uniform modulo $b$. We call $A_b$ the phase at
$b$. Define the random set
\[
    \scr=\{n\in\mathbb Z:n\not\equiv A_b\bmod b
                              \text{ for every }b\in\cB\}.
\]
This is the stationary random sieve of \cite{G,GH}, also
realizing the Mirsky measure \cite{Mir},
\cite[Proposition~2.4 and Theorem~4.1]{ELR}. Each site belongs
to $\scr$ with probability $\rho$. For any finite list of offsets
the joint law of membership is the natural frequency law of the
$r$-free indicators at those offsets from $a$. Indeed this is exact
in the limit for finitely many moduli by the Chinese remainder
theorem. At a fixed offset the upper density of positive integers
affected by the omitted moduli $b>L$ is at most
\[
      \tau(L)=\sum_{\substack{b\in\cB\\ b>L}}\frac1b
                 \asymp_r \frac{L^{\alpha-1}}{\log L}
                 \qquad(L\ge 2),
\]
by counting multiples and then using the prime number theorem.
The same tail bound holds for the independent phases. Unless
specified otherwise, sums and products over $b$ run over $\cB$.

Let $S(x)$ be the number of points of $\scr$ in $(0,x]$ at
integer $x\ge0$, extended by linear interpolation. Our path is
\[
          Y_H(t)=\frac{S(Ht)-\rho Ht}{\sigma},\qquad 0\le t\le1.
\]
We use the following results of Gorodetsky, Mangerel and Rodgers
\cite[Propositions~1.7 and 1.9, Theorems~1.10 and 1.14]{GMR}.
The multiplicative semigroup generated by $\cB$ consists of all
$r$th powers, with counting function $\lfloor x^\alpha\rfloor$.
Thus their variance formula gives $\V S(h)\sim C_r h^\alpha$,
where
\begin{equation}\label{eq:constant}
 C_r=\frac{(2\pi)^\alpha}{\pi^2}
 \cos\left(\frac{\pi\alpha}2\right)
 \Gamma(1-\alpha)\zeta(2-\alpha)
 \prod_p\left(1-\frac2{p^r}+\frac2{p^{r+1}}-\frac1{p^2}\right).
\end{equation}
For every even positive integer $q$ we have
\begin{equation}\label{eq:mom}
      \E|S(h)-\rho h|^q\ll_{r,q} h^{q\alpha/2}\qquad(h\ge1).
\end{equation}
Finally, in the uniform topology on $C[0,1]$,
\begin{equation}\label{eq:weak}
 Y_H\ \Longrightarrow\ B,\qquad
 \E B(s)B(t)=\tfrac12(s^\alpha+t^\alpha-|t-s|^\alpha),
\end{equation}
where $B$ is centered Gaussian, a standard fractional Brownian
motion of Hurst parameter $\alpha/2$. To see the stationary form
of the functional theorem, choose for each $H$ a sample size
$X\ge e^H$ so large that the law of the whole arithmetic block
is within $1/H$ in total variation of the stationary law. This
is possible by the fixed-list observation above. The arithmetic
theorem applies along this sequence, and the path is a function
of the block. For joint weak limits across distinct exponents
and at prime starting points see Keraitis \cite[Theorem~1]{KP}.
We keep $r$ fixed and study individual lattice probabilities.

\subsect{Intervals}
Fix $d\ge1$ and $c>0$. Let $I_i=(a_i,b_i]$, $1\le i\le d$,
be disjoint intervals in $(0,H]$ with integer endpoints, in
increasing order, of lengths $H_i=b_i-a_i\ge cH$. Gaps are
allowed. The symbol $b_i$ denotes an endpoint, independently of
the modulus variable $b$. Write
\[
 N_i=\#(\scr\cap I_i),\quad N=(N_i)_{i=1}^d,\quad
 \HH=(H_i)_{i=1}^d,\qquad \zzj=\frac{j-\rho\HH}{\sigma}.
\]
Let $\Sigma$ denote the covariance matrix of
$(B(b_i/H)-B(a_i/H))_{i=1}^d$ and $\Ga_\Sigma$ the centered
normal density with this covariance.

The smallest eigenvalue of $\Sigma$ is bounded below by a
positive constant depending only on $r,d,c$. Indeed
$|t|^\alpha$ is a positive multiple of
$\int_{\mathbb R}|e^{itu}-1|^2|u|^{-1-\alpha}\dd u$.
By polarization a linear combination of the increments with
zero variance would give the same linear combination of the
differences $e^{ib_i u/H}-e^{ia_i u/H}$ identically zero.
Looking successively at the leftmost endpoint with nonzero
coefficient proves independence of these differences, even for
adjacent intervals. Compactness gives the assertion.

\subsect{Prescriptions}
Fix $C\ge1$. A pattern $E$ prescribes membership or
nonmembership in $\scr$ at $m$ distinct integer sites of
$[-CH,CH]$. It is feasible if $\pr(E)>0$. With $m_+$ required members and $m_-$ required
nonmembers, assume throughout that
\begin{equation}\label{eq:ma}
       m_+\le\delta_r(\log H)^r,\qquad
       m_-\le\delta_r\frac{\log H}{\log\log H},
\end{equation}
for a sufficiently small constant $\delta_r>0$. Both are
allowed to be zero. In the arithmetic interpretation of a fixed
list we discard the finitely many starts with a nonpositive
argument.

For a function $p$ on $\mathbb Z^d$ define
$\Delta_i p(j)=p(j+e_i)-p(j)$, where $e_i$ is the $i$th unit
vector. We use multi-index notation for products of differences
and derivatives.

\begin{thm}\label{th:many}
Let $p_E(j)=\pr(N=j\mid E)$. Uniformly over the intervals above
and feasible patterns satisfying \eqref{eq:ma}, we have
\begin{equation}\label{eq:many}
       \sup_{j\in\mathbb Z^d}
       \left|\sigma^d p_E(j)-\Ga_\Sigma(\zzj)\right|\longrightarrow0.
\end{equation}
More generally, for every fixed multi-index
$\ell\in\mathbb Z_{\ge0}^d$,
\begin{equation}\label{eq:diff}
 \sup_{j\in\mathbb Z^d}
 \left|\sigma^{d+|\ell|}\Delta^\ell p_E(j)
         -\partial^\ell\Ga_\Sigma(\zzj)\right|\longrightarrow0.
\end{equation}
\end{thm}

\begin{proof}[Deduction of Theorem~\ref{th:one}]
Take the whole interval with the empty pattern. The case $\ell=0$
gives \eqref{eq:local}. Testing an integer nearest to $\rho H$
and using the strict maximum and decay of $\Ga$ gives the
asymptotic maximum and localizes every maximizer to
$|j-\rho H|=o(\sigma)$. Put $x=(j-\rho H)/\sigma$. For each
fixed $R$, uniformly on $|x|\le R$,
\begin{align*}
 &\sigma^4\{p_H(j)^2-p_H(j-1)p_H(j+1)\}\\
 &\quad=\sigma^4\{(\Delta p_H(j-1))^2
                      -p_H(j-1)\Delta^2 p_H(j-1)\}\\
 &\quad=\Ga'(x)^2-\Ga(x)\Ga''(x)+o(1)=\Ga(x)^2+o(1).
\end{align*}
The limit is bounded away from zero there. The probabilities are
positive there as well, so their successive ratios decrease
strictly. Taking $R=1$ suffices for the claim about maximizers.
\end{proof}

\begin{thm}\label{th:bridge}
Assume the hypotheses of \eqref{eq:many}. Suppose the scaled
endpoints converge to $s_i,t_i$ and $\zzj\to z\in\mathbb R^d$.
Write $Z=(B(t_i)-B(s_i))_i$ and $\Sigma_0=\Cov Z$. Then
\[
 \LP(Y_H\mid E,N=j)\ \Longrightarrow\ \LP(B^{(z)})
                   \quad\text{in } C[0,1],
\]
where the bridge is the Gaussian regression
\begin{equation}\label{eq:reg}
 B^{(z)}(t)=B(t)+\Cov(B(t),Z)\Sigma_0^{-1}(z-Z).
\end{equation}
\end{thm}

The conditioning has positive probability for all sufficiently
large $H$ by \eqref{eq:many}. In the one-interval case
$I_1=(0,H]$ and $z=0$, the regression subtracts
$\frac12(t^\alpha+1-(1-t)^\alpha)B(1)$ from $B(t)$.
With several constraints the pieces generally remain dependent.

\section{A Fourier estimate with some primes exposed}\label{sec:inversion}

Set
\[
   \eta=\alpha/16,\qquad D=H^{1-\eta},\qquad
   \F_0=\sigma(A_b:b\le D).
\]
Here $\sigma(\cdot)$ applied to a list of random variables denotes
their generated sigma-field. Split the moduli $b>D$ into two
groups $\cB_1,\cB_2$ according to the parity of the index of $p$
in the increasing list of primes. Let $\F_i$ be generated by
$\F_0$ and the phases of group $i$, for $i=1,2$. Fix a list of
$m\le(\log H)^{r+1}$ marked sites in $[-CH,CH]$.
Call an event observable if it can be read from $\F_1$ and the
membership indicators in $\scr$ at these sites, or from $\F_2$
and these indicators. In particular the full prescription $E$
is observable, as is any event in $\F_0$. Observing both groups
of phases in their entirety is not allowed here.

For an event $A$ put
\[
 \Phi_A(\xi)=\E\left[\ind_A
        \exp\left(i\xi\cdot\frac{N-\rho\HH}{\sigma}\right)\right],
       \qquad \xi\in Q_H=[-\pi\sigma,\pi\sigma]^d .
\]
We use $|\cdot|$ for Euclidean norm on vectors and
$\|\cdot\|_\infty$ for maximum norm.

\begin{prop}\label{prop:fourier}
There are $\kappa>0$ depending only on $r$ and $u>0$ depending
on $r,d,c,C$ such that for every observable $A$,
\begin{align}
  |\Phi_A(\xi)|&\le \pr(A)e^{-u|\xi|^2}+O(H^{-2\kappa})
        &&(\|\xi\|_\infty\le(\log H)^2),\label{eq:medium}\\
  |\Phi_A(\xi)|&\ll_L H^{-L}
        &&(\xi\in Q_H,\ \|\xi\|_\infty>(\log H)^2)
                                                     \label{eq:high}
\end{align}
for each fixed $L>0$. The estimates are uniform over the
intervals and the choice of $A$.
\end{prop}

We first explain precisely how we use the two bounds.
Sections~\ref{sec:prog} and~\ref{sec:occ} prove them.

\begin{cor}\label{cor:fourier}
For every observable $A$,
\begin{equation}\label{eq:dom}
       \sup_j \sigma^d\pr(A,N=j)\ll \pr(A)+H^{-\kappa}.
\end{equation}
Suppose that $\pr(A)\ge H^{-\kappa/2}$ and the conditional law
of $(N-\rho\HH)/\sigma$ given $A$ tends to
$\mathcal N(0,\Sigma_0)$ along a sequence of convergent scaled
endpoints, where $\Sigma_0=\lim\Sigma$. Then \eqref{eq:diff}
holds along the sequence with $A$ in place of $E$ for every fixed
$\ell$.
\end{cor}

\begin{proof}
Lattice Fourier inversion gives
\begin{equation}\label{eq:inv}
 \sigma^{d+|\ell|}\Delta^\ell\pr(A,N=j)
  =\frac1{(2\pi)^d}\int_{Q_H}e^{-i\xi\cdot\zzj}
       \Phi_A(\xi)\prod_{\nu=1}^d
       \big\{\sigma(e^{-i\xi_\nu/\sigma}-1)\big\}^{\ell_\nu}\dd\xi .
\end{equation}
The multiplier has modulus at most $|\xi|^{|\ell|}$ for
$|\ell|>0$, and is one for $\ell=0$. The integrated errors from
\eqref{eq:medium} and \eqref{eq:high} are $O_\ell(H^{-\kappa})$
since the first cube has polylogarithmic side and $L$ is
arbitrary. With $\ell=0$ this gives \eqref{eq:dom}.

Under the second hypothesis divide by $\pr(A)$. On any fixed
cube the integrand apart from the phase $e^{-i\xi\cdot\zzj}$
converges in $L^1$ to
$e^{-\xi^\top\Sigma_0\xi/2}\prod_\nu(-i\xi_\nu)^{\ell_\nu}$
by bounded convergence. Outside the cube the integral in absolute
value is bounded by the corresponding tail of
$|\xi|^{|\ell|}e^{-u|\xi|^2}$ plus $o(1)$. Inverting the Gaussian
gives the result uniformly in $j$. Replacing $\Sigma_0$ by
$\Sigma$ in the density derivative costs $o(1)$ uniformly by
the same integrable Gaussian bound.
\end{proof}

Taking $A$ to be the whole space proves the empty-pattern case
of Theorem~\ref{th:many} once Proposition~\ref{prop:fourier} is
proved. Indeed \eqref{eq:weak} gives the required convergence for
increments evaluated at moving endpoints on every convergent
subsequence. Compactness then gives uniformity. For general
patterns we will use \eqref{eq:dom} to make changes to the
conditioning event even when the desired atom has very small
probability.

\section{Variance along short progressions}\label{sec:prog}

Let $\scr^0$ be the set left by the moduli $b\le D$. We start
with a bound uniform in the separation between two sites. The
separations that enter the proof can be multiples of the
progression step.

\begin{lem}\label{lem:pair}
Let $J$ be an interval of at most $H$ integers. For every
$v\in\mathbb Z$ and $\varepsilon>0$,
\[
 \V\left(\sum_{n\in J}\ind_{\scr^0}(n)\ind_{\scr^0}(n+v)\right)
                     \ll_{r,\varepsilon} H^{\alpha+\varepsilon}.
\]
The case $v=0$ gives the one-site estimate.
\end{lem}

\begin{proof}
As a function of a phase modulo $b\le D$, the local test excludes
one or two residues. Its constant Fourier coefficient has modulus
at most one and its other coefficients have modulus at most
$2/b$, with normalized counting measure. Expand on the product
of the cyclic groups. Translating $n$ by one multiplies each
character term by a fixed exponential. Group terms by the product
$l$ of those primes on which the character is nontrivial. For
a given $l>1$ the frequencies of translation are distinct
$a/l^r\bmod1$, all nonzero by coprimality. Each coefficient has
modulus at most $2^{\omega(l)}/l^r$, with $\omega(l)$ the number
of distinct prime divisors. Parseval bounds the variance by
\[
 \sum_{l>1}\frac{4^{\omega(l)}}{l^{2r}}
     \sum_{a=1}^{l^r-1}\left|\sum_{n\in J}e^{2\pi i an/l^r}\right|^2
 \le \sum_{l>1}4^{\omega(l)}\min(1,H/l^r).
\]
Indeed the inner sum equals $w(l^r-w)$ with
$w=\#J\bmod l^r$, by discarding full periods and using
orthogonality. Split at $H^\alpha$ and use
$4^{\omega(l)}\ll_\epsilon l^\epsilon$ for every $\epsilon>0$.
\end{proof}

For $b>D$ write
\[
 L_{b,i}=\#\{n\in\scr^0\cap I_i:n\equiv A_b\bmod b\},
 \quad L_b=(L_{b,i})_i,\qquad
 \Gamma_b=\Cov(L_b\mid\F_0).
\]
Conditionally on $\F_0$ the $L_b$ are independent. We need
variance in each direction of $\mathbb R^d$ from either group
alone. Let
\[
           \mathcal R=\{b\in\cB:D<b\le H^{1-\eta/2}\}.
\]

\begin{lem}\label{lem:band}
For some $\lambda>0$ depending only on $r$ and some $v_0>0$
depending on $r,d,c$, with probability $1-O(H^{-\lambda})$
we have simultaneously for $i=1,2$ and $x\in\mathbb R^d$
\begin{equation}\label{eq:band}
        \sum_{b\in\mathcal R\cap\cB_i}x^\top\Gamma_b x
                              \ge v_0 H^\alpha |x|^2 .
\end{equation}
\end{lem}

\begin{proof}
Fix $b\in\mathcal R$ and put $h=H/b$, so
$H^{\eta/2}\le h<H^\eta$. We prove for any fixed matrix norm
\begin{equation}\label{eq:approx}
 \E\Gamma_b=C_r h^\alpha\Sigma+o(h^\alpha),\qquad
 \E\|\Gamma_b-\E\Gamma_b\|\ll h^\alpha H^{-\lambda}.
\end{equation}
The deterministic error in the first relation needs no rate.

\subsect{An interval between two endpoints}
Let $J$ be any interval of length $M$ between two of the
endpoints, including a possible gap, and let $L$ count sites of
$\scr^0\cap J$ hit by $A_b$. The first two conditional moments
are
\begin{align*}
  \mu_b&=\E(L\mid\F_0)=\#(\scr^0\cap J)/b,\\
  \E(L^2\mid\F_0)&=\mu_b+
   \frac2b\sum_{1\le a\le M/b}\ \sum_{n,n+ab\in J}
          \ind_{\scr^0}(n)\ind_{\scr^0}(n+ab).
\end{align*}
By Lemma~\ref{lem:pair}, the second line differs from its mean
in $L^1$ by $O_\varepsilon(h^2 H^{\alpha/2-1+\varepsilon})$.
The same holds for $\mu_b^2$ since $0\le\mu_b\le h$ and
$\V\mu_b\ll_\varepsilon H^{\alpha+\varepsilon}/b^2$. Thus the
conditional variance has fluctuations in $L^1$ of size at most
$O(h^\alpha H^{-\lambda})$ for some $\lambda>0$. Here
$(2-\alpha)\eta+\alpha/2-1<0$.

\subsect{Computing the mean}
Fix $A_b$. On the progression in $J$ the initial sieve, viewed
on the indices of the progression, has the original initial law.
In fact the affine maps on the other residue rings are bijective.
The progression has length $k$ equal to one of the two roundings
of $M/b$. Replacing the initial sieve on its indices by the full
sieve changes the first moment by $O(k\tau(D))$ and the second
by $O(k^2\tau(D))$, by coupling and summing over sites and pairs.
Consequently the variance changes by $O(k^2\tau(D))$. This is
$o(h^\alpha)$ since $(2-\alpha)\eta<(1-\eta)(1-\alpha)$.

The two rounded lengths give means differing by at most one.
By total variance and the asymptotic for $\V S(k)$ we obtain
\[
          \V L=C_r (M/b)^\alpha+o(h^\alpha)
\]
uniformly in $M$. For clarity, when $M/b=o(h)$ both terms are
$o(h^\alpha)$ by $\V S(k)\ll1+k^\alpha$ and the preceding
comparison. Otherwise one can pass to subsequences with $M/H$
bounded away from zero. To compute $\E\V(L\mid\F_0)$ one
subtracts $\V\mu_b=o(h^\alpha)$.

\subsect{Polarization and summation}
For endpoints $a\le b'\le c'\le d'$ the covariance between the
increments on $(a,b']$ and $(c',d']$ is half the sum of the
variances on $(a,d']$ and $(b',c']$ minus half those on $(a,c']$
and $(b',d']$. This identity also holds conditionally, proving
\eqref{eq:approx} by the preceding interval estimates. In each
group the sum of $h^\alpha$ on $\mathcal R$ equals $H^\alpha$
times
\[
       \sum_{p^r\in\mathcal R\cap\cB_i}\frac1p
          =\frac12\log\frac{1-\eta/2}{1-\eta}+o(1)
\]
by Mertens' theorem and the alternating sum bound. The mean
matrix therefore has the desired lower bound with room to spare.
Sum the $L^1$ errors in \eqref{eq:approx} and apply Markov's
inequality. This proves \eqref{eq:band}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:medium}]
Approximate $N$ by
\[
       N^*=(\#(\scr^0\cap I_i))_i-\sum_{b>D}L_b .
\]
The series is almost surely finite by summability of the expected
number of hits. The excess deletions at any site are bounded by
the number of pairs of later hits there. Hence
\begin{equation}\label{eq:overlap}
    \E\|N-N^*\|_1\le H\tau(D)^2/2
                    \ll \sigma H^{-\lambda'}
\end{equation}
for some $\lambda'>0$ depending on $r$, since
$1-2(1-\alpha)(1-\eta)<\alpha/2$. For
$\theta=\xi/\sigma$ with $\|\xi\|_\infty\le(\log H)^2$ the
replacement in $\Phi_A$ costs $O(H^{-\lambda'}(\log H)^2)$.

Suppose for example $A$ uses $\F_1$ and the marked sites.
Replace the marked indicators by those of $\scr^0$. This changes
the event on a set of probability at most $m\tau(D)$, which
is $O(H^{-2\kappa})$ after reducing $\kappa$. It costs at most
this amount in the characteristic function and in $\pr(A)$.
We can thus assume $A\in\F_1$. Condition on $\F_1$. The terms
from $\cB_2$ are independent under this conditioning. For
$b\in\mathcal R\cap\cB_2$, $\|L_b\|_1\le1+H^\eta$, so
$\theta\cdot L_b=o(1)$ uniformly. Taking a conditionally
independent copy $L'_b$ gives
\[
 1-\left|\E(e^{i\theta\cdot L_b}\mid\F_0)\right|^2
   =\E\big(1-\cos(\theta\cdot(L_b-L'_b))\mid\F_0\big)
   \gg\theta^\top\Gamma_b\theta .
\]
The product of the moduli of the characteristic functions is
therefore at most $e^{-u|\xi|^2}$ on the good event of
Lemma~\ref{lem:band}. The other factors have modulus at most one.
This argument passes to the infinite product by bounded
convergence. Multiply by $\ind_A$ and integrate. The exceptional
probability and the replacement error are $O(H^{-2\kappa})$ upon
choosing $\kappa>0$ sufficiently small. The two groups have
symmetric roles.
\end{proof}

\section{The largest prime powers and the exact count}\label{sec:occ}

Grimmett and Hall \cite[Sections~2 and 3]{GH} already used
an occupancy problem to estimate the largest atom. They count
the hits by large moduli and then study how many boxes the hits
occupy. We keep the possibility of a miss in each throw.
Each throw can hit at most one of $m$ sites. The
probability of hitting a given site may change from throw to
throw. For the classical occupancy problem with a common
allocation law, see for instance Hwang and Janson \cite{HJ}.
Here the required bound concerns several groups of sites
simultaneously.

\begin{lem}\label{lem:occ}
Partition $m$ sites into $d$ classes of sizes $m_i>0$. In throw
$l$ hit each particular site with probability $v_l$ and miss all
sites with probability $1-mv_l$. Suppose
$0\le mv_l\le1/2$ and $\sum_l v_l\le1$. Let $T_i$ count the
unhit sites in class $i$ after the independent throws. For
$\theta\in[-\pi,\pi]^d$ and any $i$ we have
\begin{equation}\label{eq:occ}
      \left|\E e^{i\theta\cdot T}\right|
       \le \exp\left(-c_1 m_i\sin^2(\theta_i/2)\sum_l v_l\right)
\end{equation}
with an absolute constant $c_1>0$. Countably many throws are
allowed.
\end{lem}

\begin{proof}
Write $U$ for the total number of unhit sites. Given $U=k$
before a throw of parameter $v$, the next total is $k-1$ with
probability $kv$ and $k$ otherwise. The probability generating
polynomial therefore changes by
\begin{equation}\label{eq:poly}
                 f(z)\longmapsto f(z)+v(1-z)f'(z).
\end{equation}
Starting with $z^m$, all zeros remain real and nonpositive.
Indeed when $v>0$ and the old roots are distinct and nonpositive,
the values at these roots have alternating signs given by
$f'$. There is one zero between each consecutive pair. The
leading coefficient is multiplied by $1-mv>0$, placing the last
zero to the left of the smallest old root. Multiple roots follow
by continuity. After normalization at $1$ the generating
polynomial thus factors as
\[
                  \prod_{k=1}^m(1-u_k+u_k z),\qquad 0\le u_k\le1 .
\]
For infinitely many throws the total has an almost sure limit
and the set of such products is compact.

We need a lower bound for
$W=\V U=\sum_k u_k(1-u_k)$ at the end. The mean at every
stage is at least $m\prod_l(1-v_l)\gg m$. At a throw of parameter
$v$ the new variance is
\[
 (1-v)^2\V U+\E[Uv(1-Uv)]
               \ \ge\ (1-v)^2\V U+\tfrac12 v\,\E U
\]
in terms of the old total. Iterating and using the same product
bound gives $W\gg m\sum_l v_l$.

The set of unhit sites is exchangeable. To obtain its entire
law, assign independent Bernoulli variables with probabilities
$u_1,\ldots,u_m$ to the sites by a uniform independent
permutation. This gives the correct total and is uniform given
the total. Keep the factors for class $i$ and bound all others
by one. Since
$|1-u+ue^{it}|^2=1-4u(1-u)\sin^2(t/2)$, the resulting
bound is the average over uniform $m_i$-subsets $J$ of
\[
             \prod_{k\in J}e^{-2u_k(1-u_k)\sin^2(\theta_i/2)}.
\]
By Maclaurin's inequality this is at most the $m_i$th power of
the arithmetic mean of the $m$ factors. One can see this by
replacing any two factors by their average, which only increases
the elementary symmetric sum, and iterating on a largest and a
smallest factor. Since $u_k(1-u_k)\le1/4$, the arithmetic mean
is at most $1-c_2 (W/m)\sin^2(\theta_i/2)$ for an absolute
$c_2>0$. This proves \eqref{eq:occ}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:high}]
Suppose $A$ uses $\F_1$ and the marked sites. Fix all phases
except those in $\cB_2$ with $b>4CH$. For each of these larger
phases reveal whether it hits a marked site and, if so, which
one. Since the marked sites and the window lie in $[-CH,CH]$,
a revealed hit affects no other site of interest. The event $A$
and all contributions to $N$ from marked sites are now known.

Let $m_i$ count the unmarked candidates in $I_i$ left by the
fixed phases. Except with probability $O(e^{-c_3 H})$ we have
$m_i\gg H$ for all $i$. Indeed the moduli up to $4CH$ hit at
most
\[
          H_i\sum_p p^{-r}+O_C(H^\alpha)
\]
sites of $I_i$, with $\sum_p p^{-r}\le\zeta(2)-1<1$.
The larger moduli in $\cB_1$ hit no more sites than the number
of their throws hitting $(0,H]$, a sum of independent Bernoulli
variables of mean at most $H\tau(4CH)=o(H)$. Its exponential
moment at one is at most $\exp((e-1)H\tau(4CH))$. The $m$
marked sites themselves cost only $o(H)$ further candidates.

The prime number theorem and alternation give
$\gg_C H^\alpha/\log H$ moduli of group 2 in $(4CH,8CH]$.
Except with probability $O_L(H^{-L})$ for every $L$, at least
half of them miss the marked sites. Indeed the number that hit
is a sum of independent indicators of mean in total at most
$m\tau(4CH)=o(1)$, so we may use the same exponential moment
bound.

Conditional on the information revealed, the remaining free
phases are independent and uniform away from the $m$ marked
residues. Each acts on the unmarked candidates as in
Lemma~\ref{lem:occ} with $v=1/(b-m)$. We have $Hv\le1/2$
for large $H$. The sum over free phases of $v$ is $o(1)$
and outside the exceptional sets is at least a constant times
$H^{\alpha-1}/\log H$. Choose $i$ maximizing $|\xi_i|$ and
take $\theta=\xi/\sigma$. The conditional characteristic
function on this good event is bounded in modulus by
\[
              \exp(-c_4\|\xi\|_\infty^2/\log H)
\]
by \eqref{eq:occ}. This is $O_L(H^{-L})$ for every $L$ in
the stated range. Integrating with the factor $\ind_A$ proves
\eqref{eq:high}. The same proof works with the groups reversed.
This completes Proposition~\ref{prop:fourier}.
\end{proof}

\subsect{An alternative using pairs of residues}
For prime powers one can replace the polynomial calculation by
a direct exposure of independent fair choices. Isolating primes
with disjoint sites of influence also occurs in Keraitis
\cite[Section~5, Lemma~2]{KD} for a sieve with random phase
changes. We give the static argument since it permits additional
restrictions on the pairs.

If $A$ uses $\F_1$ and the marked sites, reserve group 2,
and conversely. Leave free only the primes of the reserved group with
$4CH<b\le8CH$. Their number $M$ has order $H^\alpha/\log H$.
Fix the other phases and choose $i$ maximizing $|\xi_i|$.
As above, outside an event of exponentially small probability
at least $c_6 H$ unmarked candidates remain in $I_i$.
For each free modulus pair every residue hitting one of these
candidates with a distinct residue missing all of $[-CH,CH]$.
There are enough such residues since this domain contains at
most $2CH+1$ integers. Keep each unused residue as a singleton.

Reveal the pair or singleton containing each free phase. The
event $A$ is determined, and inside the pairs there remain
independent fair choices. Each modulus gives a pair with
probability bounded below. Except with probability $e^{-c_7 M}$
there are at least $c_8 M$ pairs, by the exponential moment
bound for independent indicators. Label every revealed set by
its unique potential site in $[-CH,CH]$, if any, including
singletons. For each modulus the probability of any given
nonempty label is at most $2/b$. In any fixed order the
conditional chance of repeating an earlier nonempty label is
therefore $O(M/H)$. The probability of at least $\epsilon M$
repetitions is at most
$2^M(O(M/H))^{\lceil\epsilon M\rceil}$, by choosing the
repeating indices and multiplying the conditional bounds.
A label used $l\ge2$ times accounts for $l-1$ repetitions and
at most $2(l-1)$ indices. Choose $\epsilon<c_8/4$.

We have retained $\gg M$ pairs with unique labels, outside an
event of probability $O_L(H^{-L})$ for every $L$. Fix all
other choices. Each retained coin changes just $N_i$ by one,
on a distinct site. Thus the conditional characteristic
function is bounded in modulus by
$|\cos(\xi_i/(2\sigma))|^{c_9 M}$, which again gives
\eqref{eq:high}.

\section{Conditioning on a pattern}\label{sec:patterns}

An event of small probability cannot simply be discarded under
a local conditioning. We first replace the prescription by one
that can be read from the initial primes, controlling the error
even at an individual atom. We then show that under this new
event the normalized path still has the weak limit
\eqref{eq:weak}.

For an even $q>2/\alpha$,
stationarity and \eqref{eq:mom} imply
\begin{equation}\label{eq:dyad}
          \E|Y_H(t)-Y_H(s)|^q\ll_q |t-s|^{q\alpha/2}.
\end{equation}
At grid points this follows immediately. Inside one grid cell the
increment is the grid increment multiplied by $H|t-s|\le1$.
For a general interval split off the two partial cells and use
the grid estimate on the intervening interval. At dyadic level
$l$ the expected maximum of adjacent absolute increments is
therefore $O_q(2^{-l(\alpha/2-1/q)})$, by bounding its $q$th
moment by the sum of the moments. Approximating each endpoint
by dyadic points from below and summing over levels $l\ge L$
bounds $\E\omega(Y_H,2^{-L})$ by twice the sum of these
estimates. In particular
$\sup_H\E\|Y_H\|_\infty<\infty$ and
$\lim_{\delta\downarrow0}\sup_H \E\omega(Y_H,\delta)=0$, where
$\omega(f,\delta)=\sup_{|s-t|\le\delta}|f(t)-f(s)|$.

\begin{lem}\label{lem:pres}
For a feasible pattern as in Theorem~\ref{th:many} there is an
event $E_*\in\F_0$ such that, uniformly in the pattern,
\begin{align}
 \pr(E_*)&\sim\pr(E),\qquad \pr(E_*)\ge H^{-\kappa/2},
                                                \label{eq:prob}\\
 \pr(E\mathbin{\triangle} E_*)+
    \sup_j\sigma^d\pr(E\mathbin{\triangle}E_*,N=j)
                          &=o(\pr(E)).             \label{eq:err}
\end{align}
We have $\LP(Y_H\mid E_*)\Longrightarrow\LP(B)$.
Moreover
\begin{equation}\label{eq:mod}
 \E(\omega(Y_H,a)\mid E_*)\le
     (1+o(1))\E\omega(Y_H,a)+o(1)
\end{equation}
uniformly for $0\le a\le1$.
\end{lem}

\begin{proof}
Put $L=\log H$ and $\gamma=\alpha/16$. All the errors below that are bounded by
a negative power of $H$ have exponents depending only on $r$.
Choose a small $\xi_0>0$ and then make $\delta_r$ sufficiently
small. More precisely we can take
\[
 0<\xi_0<\min\{\kappa/4,\ \gamma/(6r),\
                        (1-\eta)(1-\alpha)/3\}.
\]

\subsect{A lower bound on the probability}
The condition that the $m_+$ specified members survive has
logarithmic cost $O_r(m_+^\alpha)\ll_r\delta_r^\alpha L$.
For $m_+>0$ the local factors at $p^r\le2m_+$ are at least
$1/p^r$ by feasibility. Use $\sum_{p\le x}\log p\ll x$ for
their product. The remaining factors are at least $1-m_+/p^r$,
with total logarithmic cost $O_r(m_+^\alpha)$ by summing over
integers. For $m_+=0$ the cost is zero.

For each prescribed nonmember choose a distinct prime in
$[L^{r+3},2L^{r+3}]$ dividing none of its differences from
the prescribed members. Each choice excludes $O_C(m_+L)$ primes
by the size of these nonzero differences, and at most $m_-$
earlier choices. The prime number theorem leaves enough primes.
Fix the corresponding phases to hit their assigned sites. The
additional logarithmic cost is $O_r(m_-\log L)\ll_r\delta_r L$.
Thus $\pr(E)\ge H^{-\xi_0}$ for large $H$ on choosing
$\delta_r$ small enough.

\subsect{Removing the later primes}
Let $E_0$ be the prescription read on $\scr^0$. The event
$E\mathbin{\triangle}E_0$ is contained in the union of two
observable events, namely a hit on one of the prescribed sites
by group 1 or by group 2. Each has probability at most
$m\tau(D)$. By \eqref{eq:dom} the left side of \eqref{eq:err}
with $E_0$ in place of $E_*$ is $O(m\tau(D)+H^{-\kappa})$.

\subsect{Recording the exceptional phases}
Choose $w=c'_r L$ with $c'_r$ small enough that
$\prod_{p\le w}p^r\le H^\gamma$. Reveal the phases for $p\le w$.
Reveal also the list $T$ of primes with $w<p\le D^\alpha$ whose
phases hit a prescribed \emph{nonmember}, and their phases.
This records the witnesses to the required absences. Put
\[
          E_*=E_0\cap\left\{\prod_{p\in T}p^r\le H^\gamma\right\}.
\]
Independence gives
\[
      \E\prod_{p\in T}\sqrt p
       \le\prod_{p>w}(1+m_-p^{1/2-r})\le e^{O_r(m_-)}=H^{o(1)}.
\]
The list fails the product bound with probability
$O(H^{-\gamma/(3r)})$. This failure is observable, so
\eqref{eq:dom} applies again. Our choice of $\xi_0$ proves
\eqref{eq:prob} and \eqref{eq:err}.

For each choice of revealed data compatible with $E_*$, all
required absences are accounted for. The unrevealed initial
phases must avoid every prescribed site. Avoidance of the
nonmembers is part of specifying the list $T$. The probability
of avoiding all sites can tend to zero, so we need a relative
estimate.

\subsect{What a small product of fixed moduli costs}
Fix any phases on a list of moduli with product $P\le H^{4\gamma}$.
Start from the unrestricted sieve. Translate all phases by a
common integer in $[0,P)$ to match those fixed values. By the
Chinese remainder theorem the translation depends only on the
old phases on the list and the target values. The other phases
after translation are thus still independent and uniform. Each
prefix count changes by at most $2P$, so the change of path in
uniform norm is at most
\begin{equation}\label{eq:shift}
            2H^{4\gamma}/\sigma\ll_r H^{-\alpha/4}.
\end{equation}
This controls any fixed bounded Lipschitz test $f$ of the path
and also $f(Y_H)=\omega(Y_H,a)$, uniformly in $a$, since this
last test is $2$-Lipschitz and has uniformly bounded expectation.
The revealed values above use a product at most $H^{2\gamma}$.
We can afford another factor $H^{2\gamma}$.

\subsect{Expanding the avoidance condition}
With the revealed phases fixed, use the independent law on all
other phases before imposing avoidance. First impose it only for
unrevealed $b$ with $w^r<b\le H^\gamma$. Let $J_b$ indicate a
hit on a prescribed site and let $q_b=\E J_b\le m/b\le1/2$,
taking $\delta_r$ small. Set $U=L/\log w$ and
$\beta=1-1/\log w$. For a constant $K_r$ independent of
$\delta_r$,
\begin{equation}\label{eq:tilt}
       \sum_b q_b b^{1-\beta}
        \le m\sum_{p>w}p^{-r\beta}
        \le K'_r m\,w^{1-r}/\log w
        \le K_r\delta_r U ,
\end{equation}
for suitable constants $K'_r,K_r$.
Here $w^{r(1-\beta)}=e^r$ and the prime counting bound sums
geometrically over dyadic intervals. In this step sums and
products over $b$ refer to the unrevealed moduli in the indicated
range. The probability of avoidance is at least
$\exp(-2K_r\delta_r U)$.

Expand $\prod_b(1-J_b)$ in increasing order, selecting either
$1$ or $-J_b$ at each step. As soon as the product $d'$ of
the selected hit moduli exceeds $H^\gamma$, stop expanding that
term, retaining the remaining avoidance tests as factors.
In every term $d'\le H^{2\gamma}$, including the last hit.
The selected set determines the term. The sum of the
probabilities of its selected hits, summed over all terms, is
at most $\prod_b(1+q_b)\le\exp(K_r\delta_r U)$. For stopped
terms alone this sum is bounded by
\[
     H^{-\gamma(1-\beta)}\prod_b(1+q_b b^{1-\beta})
                     \le\exp((K_r\delta_r-\gamma)U).
\]

Multiply this expansion by $f(Y_H)-\E f(Y_H)$, where the
subtracted expectation is for the original unrestricted sieve.
For a term expanded to the end with $d'\le H^\gamma$, condition
on all selected phases. By \eqref{eq:shift} the absolute value
of the resulting centered expectation is $O_f(H^{-\alpha/4})$.
For a stopped term drop the remaining avoidance factors in an
absolute upper bound. With its selected phases fixed, the
expectation of the absolute centered test is $O_f(1)$, again
by \eqref{eq:shift}. Both bounds hold uniformly for the modulus
tests. Dividing by the probability of avoidance, the total
error is
\[
 O_f\left(H^{-\alpha/4}e^{3K_r\delta_r U}+
                      e^{(3K_r\delta_r-\gamma)U}\right)=o(1)
\]
if $3K_r\delta_r<\gamma$. The first term tends to zero since
$U=o(L)$.

The remaining unrevealed initial moduli $b>H^\gamma$ avoid
the sites with probability at least $1-m\tau(H^\gamma)=1-o(1)$
independently of the preceding constraints. Conditioning on
this event costs $o(1)$ for bounded tests, and increases the
upper bound on the nonnegative modulus test by at most a factor
$1+o(1)$. Finally mix over the revealed data. This proves
\eqref{eq:mod} and, by \eqref{eq:weak}, the asserted weak
convergence under $E_*$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:many}]
By \eqref{eq:prob} and \eqref{eq:err} the weak convergence
in Lemma~\ref{lem:pres} holds under $E$ too. This event is
observable using the actual membership indicators at the marked
sites. Corollary~\ref{cor:fourier} thus gives \eqref{eq:diff}
directly on every subsequence of converging endpoints, with
$\pr(E)\ge H^{-\xi_0}$ as in the proof of Lemma~\ref{lem:pres}.
The case $\ell=0$ is \eqref{eq:many}. Compactness gives uniformity.
\end{proof}

\section{Tightness at an individual atom}\label{sec:bridges}

Fix a sequence as in Theorem~\ref{th:bridge}. By the local limit
theorem and Lemma~\ref{lem:pres},
\[
 \pr(E_*,N=j)\sim\pr(E,N=j)\sim
       \pr(E)\sigma^{-d}\Ga_{\Sigma_0}(z).
\]
Thus changing $E$ to $E_*$ costs $o(1)$ in total variation
under the exact count conditioning. Even with $E_*$ fixed, a
direct division by the probability of $N=j$ would lose a factor
of order $\sigma^d$. We first split the path into three terms to
which \eqref{eq:dom} applies separately.

For $i=0,1,2$ define $W_i=\E(Y_H\mid\F_i)$ by conditional
expectation at grid points followed by linear interpolation.
The two groups act independently given $\F_0$. Their interaction
contributes only where their effects overlap.

\begin{lem}\label{lem:remainder}
For every $\epsilon>0$ and some $a>0$, for large $H$,
\[
 \pr\left(\|Y_H-W_1-W_2+W_0\|_\infty>\epsilon\right)
                       \le \exp(-H^a).
\]
\end{lem}

\begin{proof}
Let $R_i(n)$ indicate that group $i$ hits $n$, with
$q_i=\E R_i(n)\le\tau(D)$, for $i=1,2$. Expand the survival
indicator
$\ind_{\scr^0}(n)(1-R_1(n))(1-R_2(n))$ and subtract the two
conditional expectations, adding back the initial one. Before
normalization, the contribution to the remainder is
\[
           \ind_{\scr^0}(n)(R_1(n)-q_1)(R_2(n)-q_2).
\]
Every prefix is consequently controlled by the sum over the
whole window of
$R_1 R_2+q_2R_1+q_1R_2+q_1q_2$.

Set $M=1+H^\eta$ and $\tau=\tau(D)$. For a deterministic subset
$J$ of the window let $V_i(J)$ count the hits of group $i$ on
$J$ with multiplicity. This is a sum of independent variables
in $[0,M]$ of total mean at most $\#J\,\tau$. Convexity on
$[0,M]$ gives
\[
          \E\exp(V_i(J)/M)\le\exp((e-1)\#J\,\tau/M).
\]
Thus each $\sum_n R_i(n)$ is at most $4H\tau$ except with
probability $\ll\exp(-c_5 H\tau/M)$. Next condition on the
first group and take $J$ to be the sites it hits. On
$\#J\le4H\tau$ the chance that $V_2(J)>\epsilon\sigma/2$ is
at most
\[
            \exp\big((4(e-1)H\tau^2-\epsilon\sigma/2)/M\big).
\]
We have $H\tau^2=o(\sigma)$ by \eqref{eq:overlap}, and both
$H\tau/M$ and $\sigma/M$ exceed a positive power of $H$.
The other three terms contribute $O(H\tau^2)$ outside the same
exceptional sets. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bridge}]
We first show tightness, which will also let us ignore gaps of
vanishing relative length. The dyadic estimate after \eqref{eq:dyad}
bounds the expected modulus of continuity uniformly in $H$.
Hence by \eqref{eq:mod}
\begin{equation}\label{eq:cont}
       \lim_{\delta\downarrow0}\limsup_H
           \E(\omega(Y_H,\delta)\mid E_*)=0 .
\end{equation}

For each $i=0,1,2$ the event
$A_i=E_*\cap\{\omega(W_i,\delta)>\epsilon\}$ is observable.
Since $E_*\in\F_0$, conditional Jensen and Markov give
\[
     \frac{\pr(A_i)}{\pr(E_*)}
        \le\frac{\E(\omega(Y_H,\delta)\mid E_*)}{\epsilon}.
\]
Applying \eqref{eq:dom} to $A_i$ yields
\[
 \pr(\omega(W_i,\delta)>\epsilon\mid E_*,N=j)
          \ll_z\frac{\pr(A_i)}{\pr(E_*)}+o(1)
\]
by \eqref{eq:prob} and the local estimate for the denominator.
Each $W_i$ starts at zero, so \eqref{eq:cont} proves tightness
of the three laws under this conditioning. The exceptional
probability in Lemma~\ref{lem:remainder} is negligible even
after division by $\pr(E_*,N=j)$, which is bounded below by an
inverse power of $H$. This proves tightness for $Y_H$, also with
$E$ in place of $E_*$.

\subsect{Identifying the limit}
Take finitely many observation times in $(0,1)$ distinct from
the limiting endpoints. Cut each specified interval and each
gap at the corresponding grid points, rounding down. Keep all
subintervals with positive limiting relative length, including
the pieces of the exterior gaps. Pieces of vanishing relative
length have negligible normalized increments by tightness.
All prescribed intervals are unions of retained pieces for
large $H$.

Apply \eqref{eq:many} to this refined list of disjoint intervals.
In each specified interval replace the last subcount by the
total there, leaving all other coordinates unchanged. This
integer change of variables has determinant of modulus one.
After fixing the totals at $j$ and dividing by
$\pr(N=j\mid E)$, the sums against continuous functions of compact
support in the remaining normalized coordinates are Riemann
sums of mesh $1/\sigma$. Indeed if there are $k$ remaining
coordinates, the local error per term in the ratio is
$o(\sigma^{-k})$ uniformly on each compact set. The limiting
density is the joint Gaussian density in the new coordinates
at the prescribed totals $z$, divided by $\Ga_{\Sigma_0}(z)$.
It integrates to one, so no mass escapes. If $k=0$ the increments
are already fixed.

Reassembling the increments gives the evaluations of the
Gaussian process conditioned on $Z=z$, which has the regression
formula \eqref{eq:reg}. The omission of the finitely many
limiting endpoints leaves a dense set of times. Together with
tightness this determines the law on $C[0,1]$.
\end{proof}

\section{Congruences and the shape of the mass function}
\label{sec:conseq}

Two consequences illustrate different uses of Fourier control.
On a coarser lattice one can locate the transition between a
free path and a mixture of bridges. On the original lattice we
can detect positivity of determinants even when several of their
rows are nearly identical.

\begin{cor}\label{cor:congr}
Under Theorem~\ref{th:many}, for every fixed $A>0$, uniformly
in integers $1\le q\le A\sigma$ and $a\in\mathbb Z^d$,
\begin{equation}\label{eq:congr}
 q^d\pr(N\equiv a\bmod q\mid E)
   =\left(\frac q\sigma\right)^d
         \sum_{j\equiv a\bmod q}\Ga_\Sigma(\zzj)+o(1).
\end{equation}
Suppose the scaled endpoints converge as in
Theorem~\ref{th:bridge}. If $q/\sigma\to0$, the left side
tends to one and the law of $Y_H$ given $E$ and the congruence
tends to that of $B$. If $q/\sigma\to h>0$, choose a
representative $j_0\equiv a\bmod q$ with
$\|j_0-\rho\HH\|_\infty\le q/2$. Along any sequence for which
$z_{j_0}\to x$, the limiting path is a mixture of $B^{(z)}$
over $z\in x+h\mathbb Z^d$ with weights proportional to
$\Ga_{\Sigma_0}(z)$.
\end{cor}

\begin{proof}
It suffices to work along convergent subsequences of scaled
endpoints, $q/\sigma$ and $z_{j_0}$. Finite Fourier inversion
expresses the left side of \eqref{eq:congr} as
\[
   \sum_{\nu\in\mathbb Z^d\cap(-q/2,q/2]^d}
   e^{-i\xi_\nu\cdot z_{j_0}}\Phi_E(\xi_\nu)/\pr(E),
          \qquad \xi_\nu=2\pi\sigma\nu/q.
\]
The sum of the errors in Proposition~\ref{prop:fourier} is
$o(1)$ after division by $\pr(E)$. Indeed the smaller cube
contains $O_A((1+\log H)^{2d})$ frequencies and the full sum
has $q^d$ terms. Apart from these errors each absolute summand
is bounded by $e^{-u|\xi_\nu|^2}\le e^{-u(2\pi/A)^2|\nu|^2}$.
If $q/\sigma\to0$, only the zero frequency survives. For a
positive limit, weak convergence under $E$ gives the Gaussian
characteristic function at the limiting frequencies. In either
case we can therefore replace the characteristic function by
$e^{-\xi_\nu^\top\Sigma\xi_\nu/2}$ and extend the Gaussian
sum to all $\nu\in\mathbb Z^d$ at cost $o(1)$.
Poisson summation for the Gaussian gives \eqref{eq:congr}.

For the path, restrict first to $\|\zzj\|_\infty\le R$ and sum
the local formula and the bridge limit over the allowed $j$.
For each bounded continuous path test the bridge convergence
with parameter $\zzj$ is uniform in this box by subsequences
and the continuity in \eqref{eq:reg}. If the limiting mesh is
zero this is a Riemann sum against the Gaussian law of $Z$.
Otherwise it is a finite sum in the limiting box, choosing
$R$ to avoid boundary points of the limiting lattice. In both
cases \eqref{eq:congr} supplies the total mass, with a strictly
positive limit, so the omitted tails vanish as $R\to\infty$.
Mixing the bridge against the full law of $Z$ gives $B$.
\end{proof}

We next give a higher order form of central log-concavity.
Recall that a matrix is strictly totally positive if all its
minors with increasing row and column indices are positive
\cite{Pinkus}. Here we fix the order of a minor and restrict
all its entries to the central region.

\begin{cor}\label{cor:tp}
Take $N=S(H)$ and any pattern as in Theorem~\ref{th:many}.
Fix an integer $s\ge1$ and $R>0$. Uniformly for increasing
integer lists $a_1<\cdots<a_s$ and $b_1<\cdots<b_s$ with
$|a_i-b_j-\rho H|\le R\sigma$ for every $i,j$, for large $H$,
\begin{equation}\label{eq:tp}
    \det[p_E(a_i-b_j)]_{i,j=1}^s
       \gg_{r,s,R,C} \sigma^{-s^2}
                        \prod_{i<j}(a_j-a_i)(b_j-b_i)>0 .
\end{equation}
\end{cor}

\begin{proof}
Use the integral in \eqref{eq:inv} with $\ell=0$, $A=E$,
divided by $\pr(E)$, and replace $\zzj$ in the inversion phase
by a real variable $t$. This defines a real smooth function
$g_H(t)$ by conjugate symmetry. We have
$g_H((j-\rho H)/\sigma)=\sigma p_E(j)$. Differentiating under
the integral adds powers of $-i\xi$, so the proof of
Corollary~\ref{cor:fourier} gives uniform convergence to $\Ga$
with each fixed number of derivatives.

Set $x_i=(a_i-b_1-\rho H)/\sigma$ and
$y_j=(b_j-b_1)/\sigma$. Translate both lists by $R+1$, putting
all nodes in $[1,3R+1]$ without changing their differences. Let
$V(x)=\prod_{i<j}(x_j-x_i)$, and similarly for $y$. Then
\[
 \frac{\det[g_H(x_i-y_j)]}{V(x)V(y)}
              =\frac{\det[\Ga(x_i-y_j)]}{V(x)V(y)}+o(1)
\]
uniformly even for colliding limits of nodes. Indeed replace
row $i$ by the divided difference on the first $i$ nodes in
$x$, and likewise for column $j$ in $y$. The two triangular
transformations divide the determinant by the two Vandermonde
products. By the mean value theorem for divided differences
applied successively, the change in each transformed entry
on replacing $g_H$ by $\Ga$ is bounded by
$\|(g_H-\Ga)^{(i+j-2)}\|_\infty/((i-1)!(j-1)!)$.
The entries themselves stay bounded.

For the Gaussian, factor out
$(2\pi)^{-s/2}\exp(-\sum_i(x_i^2+y_i^2)/2)$. The remaining
determinant is $\det[e^{x_i y_j}]$. Apply Cauchy--Binet to the
truncated exponential series and pass to the limit. Each term
is nonnegative since for strictly increasing nonnegative integer powers
$n_j$, the determinant $\det[x_i^{n_j}]$ is positive at strictly
increasing positive nodes. To see the sign, Descartes' rule of
signs excludes a zero determinant, and at $x_i=t^{i-1}$ with
$t>1$ it is the ordinary Vandermonde in the $t^{n_j}$.
Keeping only the powers $0,\ldots,s-1$ gives the lower bound
$V(x)V(y)/\prod_{j=0}^{s-1}j!$. The factored exponential is
bounded below on our compact set. Restoring the scale and the
two Vandermonde products yields \eqref{eq:tp}.
\end{proof}

\section{The exact position of a later point}\label{sec:positions}

Condition on $0\in\scr$ and denote the resulting probability by
$\pr^0$. Write $D_k$ for the position of the $k$th positive
point, with $D_0=0$. These positions are finite almost surely,
for instance by \eqref{eq:mom} on dyadic lengths. For a finite
set $F$ of integers define
\[
             \mathfrak S(F)=\prod_p
                  \left(1-\frac{\#(F\bmod p^r)}{p^r}\right).
\]
The exact probability that $F\subset\scr$ is $\mathfrak S(F)$.

\begin{cor}\label{cor:space}
As $h\to\infty$, uniformly in integers $k\ge1$,
\begin{equation}\label{eq:space}
 \sigma_h\pr^0(D_k=h)=
   \frac1\rho\prod_p\left(1-\frac{2-\ind_{p^r\mid h}}{p^r}\right)
     \Ga\left(\frac{k-\rho h}{\sigma_h}\right)+o(1).
\end{equation}
More generally let $0=h_0<h_1<\cdots<h_d=H$, with
$H_i=h_i-h_{i-1}\ge cH$. Put $I_i=(h_{i-1},h_i]$ and
$F=\{h_0,\ldots,h_d\}$. For $0=k_0<\cdots<k_d$ set
$j_i=k_i-k_{i-1}$. Uniformly in these choices,
\[
   \sigma^d\pr^0(D_{k_i}=h_i,\ 1\le i\le d)
       =\frac{\mathfrak S(F)}{\rho}\big(\Ga_\Sigma(\zzj)+o(1)\big).
\]
\end{cor}

\begin{proof}
The event requires exactly that $F$ survive and the counts on
the specified intervals be $j$. The right endpoint of each
interval contributes one of its points. If $\mathfrak S(F)=0$
the event is impossible. Otherwise apply \eqref{eq:many} with
this membership prescription and divide the joint probability
by $\rho$.
\end{proof}

For example, the $p=2$ factor for squarefree integers is $3/4$
when $4\mid h$ and $1/2$ otherwise. The distinction persists
after normalization. To isolate it, take $h$ to be a prime
tending to infinity and compare with four times that prime,
choosing the nearest central rank in each case. The limiting
ratio of the latter normalized probability to the former is
$3/2$.

There is also a path version for the successive positions. Assume
the scaled endpoints converge, $\zzj\to z$ and the endpoint
pattern is feasible. Put $K=k_d$. Given $0\in\scr$ and $D_{k_i}=h_i$ for all $i$, linearly interpolate the following
values at $u=l/K$, for $0\le l\le K$,
\[
              R_H(u)=\frac{\rho(D_l-uH)}{\sigma}.
\]
Then
\begin{equation}\label{eq:invpath}
       R_H\ \Longrightarrow\
                \left(u\sum_i z_i-B^{(z)}(u)\right)_{0\le u\le1}
                 \quad\text{in } C[0,1].
\end{equation}
Indeed $S(D_l)=l$ gives the exact identity at the mesh points
\[
        R_H(u)=u\,\frac{K-\rho H}{\sigma}-Y_H(D_l/H).
\]
Tightness from Theorem~\ref{th:bridge} first implies
$\max_l |D_l/H-l/K|=O_{\pr}(\sigma/H)$. It then permits
replacing $D_l/H$ by $l/K$ in the path, uniformly up to
$o_{\pr}(1)$. Since $K\sim\rho H$, interpolation gives
\eqref{eq:invpath}.

\section{A finite sample of starting integers}\label{sec:integers}

For a positive integer $X$, choose $a$ uniformly in $[1,X]$ or
$(X,2X]$. Replace each test $n\in\scr$ by the test that $a+n$
is $r$-free. Denote this law by $\pr_X$. For this section take
all prescribed sites in $[0,H]$.

\begin{thm}\label{th:finite}
There exists $c_r>0$ such that when
\[
               H\longrightarrow\infty,\qquad H\le c_r(\log X)^r,
\]
Theorems~\ref{th:one}, \ref{th:many} and~\ref{th:bridge}
hold for $\pr_X$ in place of the natural frequency law, with
the same centering and scaling. Corollaries~\ref{cor:congr} and~\ref{cor:tp} hold too.
The spacing statements of
Section~\ref{sec:positions} hold as well, using $\pr_X$
conditioned on $a$ being $r$-free.
\end{thm}

The weak convergence theorem of \cite{GMR} applies in the wider
range $\log H=o(\log X)$. For the variance alone in the
squarefree case, see also \cite[Theorem~1]{GMRR} for a range
of power lengths. We will compare whole blocks. For a fixed
number of shifts compare the density estimate in
\cite[Lemma~2.5]{GMR}. The stopped expansion below was used in
\cite[Section~8, (8.3)]{Frequency} for up to $2\log X$ sites.
Here we choose a parameter tending to one to reach the larger
logarithmic scale in Theorem~\ref{th:finite}.

\begin{lem}\label{lem:tv}
For $H$ in Theorem~\ref{th:finite}, the laws of the set of
surviving sites in $[0,H]$ under $\pr_X$ and $\pr$ have total
variation distance
\[
                   \ll_r\exp(-c''_r\log X/\log H)
\]
for some $c''_r>0$.
\end{lem}

\begin{proof}
Write $k=H+1$ and $Y=X^{1/3}$. Discarding moduli $b>Y$
costs $O(k\tau(Y))$ under each law, since a positive multiple
of $b$ among the observed integers is at most $3X$.

For fixed phases and $b\le Y$, let $U_b$ act on subsets of the
$k$ sites by deleting sites in the chosen class, and on signed
measures on the subsets by pushforward. Its norm for the sum of
absolute masses is at most one. Start with unit mass on the
full set of sites. Apply the operators in increasing order of
the moduli and expand each one as
\[
                          U_b=I+(U_b-I).
\]
On a given branch let $T$ be the set of moduli at which the
difference was taken and $d_T=\prod_{b\in T} b$. Stop expanding
that branch as soon as $d_T>Y$, leaving all subsequent operators
intact. Each resulting term has $d_T\le Y^2$, and its set $T$
determines the entire branch.

A difference vanishes if its class misses the initial list.
For a term that can contribute, there are at most $k^{\#T}$
choices of the phases of $T$. For each such choice the signed
measure has norm at most $2^{\#T}$ even after any unexpanded
operators. The phase choice has probability $1/d_T$ under the
product law and $1/d_T+O(1/X)$, with error at most $1/X$, under
the arithmetic law by the Chinese remainder theorem.

For a branch expanded to the end with $d_T\le Y$, the signed
measure is determined by these phases alone. Its contribution
to the norm of the difference of expectations is therefore at
most $(2k)^{\#T}/X$. For a stopped branch the remaining
operators may be correlated with the chosen phases. Bound the
two expectations separately to obtain
$(2k)^{\#T}(2/d_T+1/X)$. For $0<\beta<1$, use
$d_T^{-1}\le Y^{\beta-1}d_T^{-\beta}$ on stopped branches and
$1\le Y^{2\beta}d_T^{-\beta}$ on every branch. The total error
is bounded by
\begin{equation}\label{eq:tree}
 O(k\tau(Y))+
 \left(2Y^{\beta-1}+\frac{Y^{2\beta}}X\right)
                       \prod_b(1+2k/b^\beta).
\end{equation}

Take $\beta=1-1/\log H$. The logarithm of the product is
$O_r(H^\alpha/\log H)$. For $b\le H$ each summand is
$O(1+\log(H/b))$. Use the prime counting bound for
$\#\{b\le x\}\ll_r x^\alpha/\log(2x)$, summing the logarithmic
part by integration against $\dd x/x$. For $b>H$ sum
$O(H/b^\beta)$ over dyadic intervals, using that $\beta-\alpha$
is bounded away from zero for large $H$. Since
$Y^{\beta-1}=\exp(-\log X/(3\log H))$ and $Y^{2\beta}/X\le
X^{-1/3}$, taking $c_r$ small enough proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
The error in Lemma~\ref{lem:tv} is smaller than every fixed
negative power of $H$. It remains negligible after any fixed
number of differences, multiplication by fixed powers of
$\sigma$ and division by the pattern probability from
Lemma~\ref{lem:pres}. For \eqref{eq:tp} the
determinant changes by less than any fixed negative power of
$H$, while the lower bound is at least a constant times
$\sigma^{-s^2}$. For \eqref{eq:congr} the factor $q^d$ is
polynomially bounded and the scaled mass stays bounded below
by compactness and the subsequence limits. For the bridge, the joint conditioning
event also has probability bounded below by a negative power of
$H$. The whole conditional path law thus transfers in total
variation. The spacing events use only sites in the block, and
for the inverse path the last specified point is the endpoint
of the block. Feasibility of a fixed list of endpoint members
gives a uniform positive lower bound for $\mathfrak S(F)$ by
the proof of Lemma~\ref{lem:pres}. If it vanishes, divisibility
makes the arithmetic event impossible as well.
\end{proof}

\section{Squarefree counts and M\"obius sums}\label{sec:mobius}

For the M\"obius function two different scales coexist. Among
$H$ consecutive values, the number of nonzero terms fluctuates
on scale $H^{1/4}$ and their signed sum on scale $H^{1/2}$.
At the level of exact integers these two statistics have the
same parity. We give their joint local law and describe the
effect of prescribing one or both statistics on the two paths.

We work here with natural frequencies, always letting the
sample size tend to infinity at fixed $H$ first. The result
holds for
\[
       f_r(n)=\lambda(n)\ind_{\{n\text{ is }r\text{-free}\}},
                  \qquad \lambda(n)=(-1)^{\Omega(n)},
\]
where $\Omega$ counts prime factors with multiplicity. In
particular $f_2=\mu$. For the intervals of
Section~\ref{sec:statements} write
\[
 M_i=\sum_{n\in I_i}f_r(a+n),\qquad
 M=(M_i)_i,\qquad V_H=\rho\,\operatorname{diag}(H_i/H)_{i=1}^d .
\]
Let $T_H$ be the path with values
$H^{-1/2}\sum_{n=1}^k f_r(a+n)$ at $k/H$, interpolated linearly.
The variables $N,Y_H$ are read on the support of $f_r$.
A pattern $E$ still refers only to membership in the support. From now on $m$ denotes a
vector of signed totals.

\begin{thm}\label{th:signs}
Under the hypotheses of Theorem~\ref{th:many}, uniformly for
$j,m\in\mathbb Z^d$,
\begin{align}
 \sigma^d H^{d/2}\pr(N=j,M=m\mid E)
   &=2^d\ind_{\{j\equiv m\bmod 2\}}\,
     \Ga_\Sigma(\zzj)\Ga_{V_H}(m/\sqrt H)+o(1),
                                                  \label{eq:joint}\\
 H^{d/2}\pr(M=m\mid E)
   &=\Ga_{V_H}(m/\sqrt H)+o(1).                  \label{eq:signed}
\end{align}
The congruence is coordinatewise.

For the path conclusions let the intervals partition $(0,H]$,
with scaled endpoints tending to $s_i,t_i$, and let
$m/\sqrt H\to y$. Write $G$ for Brownian motion of variance
$\rho$ at time one, independent of $B$, and $G^{[y]}$ for $G$
conditioned by its increments $y_i$ over $(s_i,t_i]$, by the
same regression as in \eqref{eq:reg}. In $C[0,1]^2$ we have
\begin{align}
 \LP(Y_H,T_H\mid E,N=j,M=m)&\Longrightarrow
                   \LP(B^{(z)},G^{[y]}),\label{eq:both}\\
 \LP(Y_H,T_H\mid E,M=m)&\Longrightarrow
                   \LP(B,G^{[y]}).       \label{eq:just}
\end{align}
For \eqref{eq:both} assume $\zzj\to z$ and $j\equiv m\bmod 2$.
In both limits the two processes are independent.
\end{thm}

\begin{proof}
\subsect{The signs at fixed length}
In the natural frequency law the support is $\scr$ and the signs
there are independent fair signs, independent of the choice of
support. To verify this on any fixed list, first replace the
support test by a finite sieve. It is a periodic weight in the
starting integer $a$. Multiply it by
$2^{-\#F}\prod_{n\in F}(1+\epsilon_n\lambda(a+n))$ for
a specified sign assignment on $F$. Every nonconstant term in the expansion
has average zero by Vojdanovski \cite[Theorem~1]{V} applied to
distinct shifts with a periodic weight. Removing the cutoff
costs a quantity tending to zero by the fixed-list tail bound.
This gives the claimed law. For $\mu$ see Sarnak \cite[Conjectures~1 and 11]{Sar}
for the formulation by genericity, and El Abdalaoui,
Lema\'nczyk and de la Rue \cite[Theorem~6.1]{ELR} for the
equivalence with Chowla's condition.
In particular this use of Chowla
correlations needs no uniformity in the number of shifts.

\subsect{Point probabilities}
For an independent simple symmetric walk write
$Q_n(k)=2^{-n}\binom n{(n+k)/2}$, taken to be zero at impossible
indices. At fixed support the conditional probability of $M=m$
is $\prod_i Q_{N_i}(m_i)$. Stirling's formula gives
\begin{equation}\label{eq:walk}
 \sup_k\left|\sqrt n\,Q_n(k)-
         2\ind_{\{n\equiv k\bmod2\}}\Ga(k/\sqrt n)\right|\to0.
\end{equation}
Indeed the approximation holds uniformly on each fixed central
compact after scaling, and the tails follow by monotonicity on
each side along the allowed lattice. In particular
$\sup_k Q_n(k)\ll(n+1)^{-1/2}$.

For $\|\zzj\|_\infty\le R$ with $R$ fixed, apply
\eqref{eq:walk} and \eqref{eq:many} to
$p_E(j)\prod_i Q_{j_i}(m_i)$. This gives \eqref{eq:joint} since
$j_i/H=\rho H_i/H+o(1)$ uniformly. When all $j_i\ge\rho cH/2$
the scaled product $H^{d/2}\prod_i Q_{j_i}(m_i)$ is bounded.
Thus the remaining part of this range follows by letting
$R\to\infty$ in \eqref{eq:many}. The event that any
$N_i<\rho cH/2$ has conditional probability $O_L(H^{-L})$
for every $L$, by \eqref{eq:mom}, stationarity and the lower
bound on $\pr(E)$ in Lemma~\ref{lem:pres}. This finishes the
uniform estimate, including impossible counts.

To obtain \eqref{eq:signed} sum first over the central box and
over the allowed parity class of $j$. The mesh in each scaled
coordinate is $2/\sigma$, canceling the factor $2^d$. The
errors contribute $o_R(1)$ after scaling. Outside the box,
where the counts are still proportional to $H$, the bounded
scaled walk probabilities cost at most a constant times the
conditional mass of the tail of $\zzj$. This is small for large
$R$ by the weak convergence from Lemma~\ref{lem:pres} and
\eqref{eq:err}, uniformly by subsequences. Smaller counts have
already been handled.

\subsect{Both vectors prescribed}
Given $E,N=j$, the likelihood of the signed totals $m$ is
constant over the admissible supports. Thus fixing $M=m$ leaves
the support law unchanged. In each interval the successive signs
on the support form an independent simple walk of $j_i$ steps
conditioned on endpoint $m_i$. In this enumeration the walks
are independent of the support. They will be read at the times
given by the support counts.

We recall the elementary bridge argument, in the setting of
conditioned invariance principles such as \cite{Lig}. For a
walk of $n$ steps with endpoint $k$ of the correct parity and
$k/\sqrt n$ convergent, the interpolated walk on $[0,1]$
divided by $\sqrt n$ converges to the standard Brownian bridge
with that limiting endpoint. For finite-dimensional laws divide
the product of the transition probabilities in \eqref{eq:walk}
by $Q_n(k)$ and sum on the parity lattice of mesh $2/\sqrt n$,
as in the proof of Theorem~\ref{th:bridge}. For tightness the
conditional density on the first $\lceil n/2\rceil$ steps
relative to the unrestricted walk is bounded by
$\sup_l Q_{\lfloor n/2\rfloor}(l)/Q_n(k)=O(1)$. The latter
walk is tight after scaling by the fourth moment bound
$\E|\sum_{i=1}^h\epsilon_i|^4\le3h^2$ and the dyadic argument
of \eqref{eq:dyad}. Reverse the increments for the second half.

Under the support conditioning, Theorem~\ref{th:bridge} gives
$Y_H\Longrightarrow B^{(z)}$. In the local time parameter
$u\in[0,1]$ on $I_i$, the interpolated fraction of signs read is
\[
   \frac{S(a_i+uH_i)-S(a_i)}{j_i}
                       =u+O_{\pr}(\sigma/H)
\]
uniformly by tightness and $j_i=\rho H_i+O(\sigma)$.
The indexed bridges are rescaled by
$\sqrt{j_i/H}\to\sqrt{\rho(t_i-s_i)}$. Composing with these
time changes and joining the pieces therefore gives $G^{[y]}$
jointly with the independent support limit. This proves
\eqref{eq:both}.

\subsect{Only the signed totals prescribed}
The parity summation used for \eqref{eq:signed} also gives
$\LP((N-\rho\HH)/\sigma\mid E,M=m)\Longrightarrow
\mathcal N(0,\Sigma_0)$ when $m/\sqrt H\to y$. The limiting
denominator is positive. Against any bounded continuous test on
the two paths, convergence in \eqref{eq:both} is uniform for
$\zzj$ in a fixed compact set, with $B^{(\zzj)}$ on the right.
This follows by subsequences and continuity of the regression
in $z$. Integrate over the counts and let the compact sets grow.
Mixing $B^{(z)}$ against the law of $Z$ restores $B$ and leaves
$G^{[y]}$ independent. This proves \eqref{eq:just}.
\end{proof}

The finite-sample transfer in Section~\ref{sec:integers} concerns
the support. No simultaneous range of $X$ and $H$ for these
signed assertions is claimed.

\subsect{Arithmetic input and assistance}
The result on signs is due to Vojdanovski with Codex \cite{V}.
Its written proof uses the Dirichlet case of
\cite[Corollary~1.2]{OAI}. An earlier Lean check of the affine
input used the compact formalization of GRH from the work of
Alp\"oge with Claude \cite{Alpoge}, as described in
\cite[closing note]{Orbits}.

OpenAI Codex (GPT-6) provided substantial assistance with
research, proofs, literature searches, writing, internal review
and preparation of files. No part is claimed to have been
verified and understood by a human.

\end{document}